\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\rk}{\operatorname{rk}}

\newcommand{\sS}{\mathfrak S}

\newcommand{\pproof}[1]{\par\noindent\hyperref[#1]{\textit{Proof in Section~\ref*{#1}.}}}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}
\newcommand{\sg}{\operatorname{sgn}}

\title[Integral return in arbitrary rank]{Integral return of alternating tensors at arbitrary loss with adaptive bounds and divided traces}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\date{2 January 2027}

\makeatletter
\def\@setauthors{\begingroup\normalfont\centering
  \begin{tabular}{@{}c@{\hspace{2.7em}}c@{}}
  \textsc{Santiago Pineda Montoya}&\textsc{Vedran Men{\dj}u\v{s}i\'c}\\[2pt]
  \small Colombia&\small Croatia
  \end{tabular}\par\nobreak\vspace{5pt}
  {\small\scshape Research manuscript\par}\endgroup}
\makeatother
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Integral return of alternating tensors at arbitrary loss with adaptive bounds and divided traces}}
\begin{document}
\begin{abstract}
We determine the least number of auxiliary pairs for a primitive
return of two alternating tensors of rank $d$ by integral orthogonal
pairing diagrams. At every prime $p$ the answer is
$\sum_{j\ge0}(d-(4j+1)(p-1))_+$. With an allowed loss of $b$ powers
of $p$, the same formula with $d$ replaced by $d-pb$ holds for
$0\le b<p$. For arbitrary loss we solve a factorial optimisation
and prove a cyclic bound by retaining an alternator across each
iteration. For every multiple $t\ge p^2$ of $p$, at loss
$v_p(t!)$ and rank $t+5(p-1)+k$ the exact answer is $4(p-1)+2k$
for $1\le k\le\min(4(p-1),p+(t\bmod p^2))$.
A divided transfer evaluated on signed matching orbits gives
$M_3(9u+11,v_3((9u-1)!)+1)=13$ and
$M_3(9u+12,v_3((9u-1)!)+1)=15$ for every $u\ge1$.
An adaptive two-step obstruction and a divided trace
extend these ranges. They give $M_5(91,13)=48$ and
$M_3(35,7)=25$, respectively. We also give a semialgebraic decision criterion uniform in the
rank at fixed width.
At two, the case of alternating reduction is handled
by a symplectic lift. A Schur congruence and a rational exterior power give a unit trace.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction and main results}
A pair of determinant tensors is a signed sum of matching tensors.
Scalar contraction can lose divisibility information since its
usual evaluation is $d!$ in rank $d$. We ask how many additional
paired positions suffice to return a primitive matching state after
a single use of the two tensors. Integral cycle-class tests motivate this question. For the related problem of contractions into a determinant line see \cite{det25}. Here we determine the exact auxiliary size for primitive return in every rank. No geometric assumption enters
this diagram problem.

\subsection{Diagrams and primitive return}
Let $p$ be a prime, $q=p-1$, $R=\Z_p$ and $V$ a free $R$-module
of rank $d\ge1$ with a perfect symmetric form $g$.
For a basis $e_1,\ldots,e_d$ and its
$g$-dual $e^1,\ldots,e^d$ put
\[
 \gamma=\sum_i e_i\otimes e^i,\quad h=\det(g(e_i,e_j)),\quad
 \Omega=\sum_{\sigma\in\sS_d}\sg(\sigma)
            e_{\sigma(1)}\otimes\cdots\otimes e_{\sigma(d)},\quad
 y=h^{-1}\Omega\otimes\Omega .
\]
Use permutations, contractions by $g$, insertions of $\gamma$ and
identities, allowing tensor products, compositions and $R$-linear
combinations. We call the resulting maps diagrams. A matching on
$2m$ letters places one $\gamma$ at each of its pairs. Their span
is $D_m\subset V^{\otimes 2m}$, with $D_0=R$.
Contracting the last half of $y$ against $d$ inputs identifies $y$
with the unnormalised alternator
$A_d=\sum_{\sigma\in\sS_d}\sg(\sigma)\sigma$ on $V^{\otimes d}$,
since contraction with $\Omega$ gives $h$ times the determinant of
the inputs. In particular $y$ is itself a sum of matchings with signs.
Use $A_r$ for the same signed sum on $r$ slots, including $A_0=1$.

For an integer $b\ge0$ define $M_p(d,b)$ to be the least $m\ge0$
for which some diagram $F$ and state $c\in D_m$ satisfy
\[
 F:V^{\otimes(2d+2m)}\longrightarrow V^{\otimes2m},\qquad
 F(y\otimes c)=p^b c,\qquad c\notin pV^{\otimes2m}.
\]
This definition uses the actual tensor lattice. A return with a
smaller loss can be multiplied by a scalar to give one at $b$.
Write $x_+=\max(x,0)$ and for integers $t$ define
\[
                         L(t)=\sum_{j\ge0}(t-(4j+1)q)_+ .
\]

\begin{introtheorem}[Exact integral return]\label{A}
For the indicated forms and every $d\ge1$,
\[
                         M_p(d,0)=L(d).
\]
For fixed $p$ this is $d^2/(8q)+O(d)$. At $p=3$ and $d=11$
the minimum is ten.
\pproof{proofA}
\end{introtheorem}

\begin{introtheorem}[Allowed loss]\label{B}
For $0\le b<p$ one has $M_p(d,b)=L(d-pb)$. More generally, let
$t_b$ be the largest multiple of $p$ with $v_p(t_b!)\le b$, where
$v_p(p)=1$. Then
\[
               L(d-pb)\le M_p(d,b)\le L(d-t_b).
\]
For arbitrary $b$, $M_p(d,b)=0$ precisely if $v_p(d!)\le b$.
\pproof{loss}
\end{introtheorem}

For $d\le5q$ only the first term can contribute, so $M_p(d,0)=(d-q)_+$. Two elementary comparison sums are
\[
 U(d)=\sum_{j\ge0}(d-(2j+1)q)_+,\qquad W(d)=\sum_{j\ge1}(d-jq)_+.
\]
Deleting nonnegative summands gives $L(d)\le U(d)\le W(d)$. The leading constant of $U$ is twice that of $L$, by summing the arithmetic progressions. The formulas here
concern the return operation. They do not assert algebraicity of
a volume class or furnish an input cycle.

At high losses the two elementary bounds can differ.
In Section~\ref{cyclic}, Theorem~\ref{cyc} retains the alternating
size between consecutive iterations. Theorem~\ref{high} determines
the minimum beyond $t_b+5q$ on a family at every prime, and
Corollary~\ref{gap} treats the first missed factorial valuation.
For example $M_3(20,4)=10$, while $M_3(20,3)=13$ by the following stronger method.

\subsection{Further results}
Theorem~\ref{divided} in Section~\ref{transfer} gives, for every
$u\ge1$ and $k=1,2$,
\[
 M_3(9u+10+k,v_3((9u-1)!)+1)=11+2k.
\]
The proof needs only two finite matrices, irrespective of $u$.
Theorem~\ref{uniform} in Section~\ref{decision} gives a uniform
semialgebraic criterion after removing the forced factorial.
It yields linear inequalities and congruences on geometric rank
sequences. Corollary~\ref{algorithm} decides the problem in
principle even outside this stable range.
Section~\ref{adaptive} gives two additional methods. Theorem~\ref{cross}
uses an unexpanded intermediate tensor to treat double jumps.
Theorem~\ref{eight} covers $1\le k\le8$ in the displayed formula
by a signed representative construction, independently of
the two large matrices.

\section{Proof strategy and dependencies}
One bound counts parallel edges after iterating a diagram. For the
converse we choose a consecutive list of exponents with multiplicities
at most $q$ and centre it at zero. An exponent of absolute value
$k>0$ uses a cycle of $k$ slots. Changing its sign uses a partial
transpose. An extra alternating slot for each odd exponent brings
the number of slots to $2L(d)$. We compute the trace on a rational
subspace and then work on its intersection with the integral lattice.

\begin{center}
\begin{tikzpicture}[a/.style={draw,rounded corners,align=center,text width=35mm,
 font=\footnotesize,minimum height=10mm,inner sep=2pt},
 t/.style={a,thick,fill=black!6},ex/.style={a,dashed,draw=citeblue},
 ar/.style={-{Stealth[length=1.7mm]}}]
\node[a] (s) at (0,0) {Schur congruence\\Lemma~\ref{schur}};
\node[ex] (h) at (4.55,0) {Compact averages\\\cite[Theorems 1.1--1.2]{VV}};
\node[a] (m) at (9.1,0) {Matching lattice\\Lemma~\ref{basis}};
\node[a] (u) at (0,-1.6) {Parity correction\\Lemma~\ref{avg}};
\node[a] (t) at (4.55,-1.6) {Signed cycles\\Lemma~\ref{trace}};
\node[a] (l) at (9.1,-1.6) {Integral lift\\Lemma~\ref{lift}};
\node[a] (p) at (0,-3.2) {Edge count\\Lemma~\ref{edge}};
\node[t] (A) at (4.55,-3.2) {Theorem~\ref{A}\\Exact return};
\node[t] (B) at (9.1,-3.2) {Theorem~\ref{B}\\Allowed loss};
\draw[ar] (s)--(u);\draw[ar] (h)--(u);\draw[ar] (u)--(t);
\draw[ar] (t)--(A);\draw[ar] (m)--(l);\draw[ar] (l)--(A);
\draw[ar] (p)--(A);\draw[ar] (A)--(B);\draw[ar] (l)--(B);
\node[a] (g) at (0,-4.85) {Cyclic lower bound\\Theorem~\ref{cyc}};
\node[t] (d) at (4.55,-4.85) {Skipped values\\Theorem~\ref{divided}};
\node[a] (z) at (9.1,-4.85) {Finite matrices\\Lemma~\ref{certificate}};
\node[ex] (k) at (0,-6.5) {Field elimination\\\cite{Macintyre,Dub}};
\node[t] (x) at (4.55,-6.5) {Rank compression\\Theorem~\ref{uniform}};
\node[t] (y) at (9.1,-6.5) {General decision\\Corollary~\ref{algorithm}};
\draw[ar](g)--(d);\draw[ar](z)--(d);
\draw[ar](k)--(x);\draw[ar](x)--(y);
\end{tikzpicture}
\end{center}
The dashed boxes denote the outside integration and elimination rules. We provide the tableau, congruence and lifting arguments.
In particular the arithmetic does not require reducing a rational
Haar projector modulo $p$.

\section{The lattice and a sharp lower bound}
\begin{lemma}[Parallel edges]\label{edge}
Every return with loss $b$ on $2m$ positions satisfies
\[
 m\ge n(d-pb)-\binom{2n}{2}q
 \quad\text{for all } n\ge0.
\]
Consequently $m\ge L(d-pb)$.
\end{lemma}
\begin{proof}
The case $n=0$ is immediate. Iterate the return $n$ times and
expand the operations and the initial state into diagrams and
matchings. A primitive coordinate of the returned state has
valuation $nb$ after scaling by $p^{nb}$, so some term at this
coordinate has valuation at most $nb$. Metric paths transmit indices
and closed loops give $d$. The remaining $2n$ vertices carry copies
of $\Omega$ up to the overall unit $h^{-n}$. Within one vertex a
pair gives zero by alternation. Write $e_{ij}$ for the number of
edges between vertices $i<j$. There are $2nd$ half-edges, at most
$2m$ of which reach the outputs. Thus $\sum_{i<j}e_{ij}\ge nd-m$.

In any basis an edge carries the two indices at its endpoints
and the corresponding Gram entry. On parallel edges the indices
at either fixed vertex are distinct in a nonzero summand.
Permuting these ordered pairs of indices acts freely and preserves
the product of the two local signs and all metric factors. The product of these
permutation groups acts freely, so the term is divisible by
$\prod_{i<j}e_{ij}!$. Thus
\[
 \sum_{i<j}\lfloor e_{ij}/p\rfloor\le nb,\qquad
 nd-m\le pnb+\binom{2n}2 q .
\]
The maximum of $nt-\binom{2n}2 q$ over $n\ge0$ is $L(t)$,
since the successive increments are $t-(4n+1)q$.
\end{proof}

\subsection{Two integral models}
If $p$ is odd, polarisation modulo $p$ gives a vector of unit norm,
and splitting off its line successively gives an orthogonal basis
with unit norms. At $p=2$ a nonalternating reduction likewise has an
orthonormal basis over $\F_2$. Indeed split unit lines until the
remaining space is alternating, and split the latter into symplectic
planes by taking vectors $u,v$ of pairing one and passing to their
orthogonal complement. One unit line with generator $e$ and such
a plane can be replaced by the three orthonormal vectors
$e+u,e+v,e+u+v$. Lift the resulting basis and orthogonalise using
unit pivots. This gives our first model.

If the reduction at two is alternating, $d$ is even and we lift
a symplectic basis of the reduction. In these coordinates use a
second, auxiliary model with alternating form $J$ over $\Z_2$,
the orthogonal sum of planes with matrix
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
Its Gram matrix and inverse agree with the actual ones modulo two.
In the auxiliary model insert the tensor of the inverse matrix
and orient each inserted pair by its position order. Reversing the
order changes only a sign. In the two models call the matching
span $D_m^{\rm mod}$, using the original symmetric form for
the first model. We do not assume saturation for the actual
symmetric lattice with alternating reduction.

A standard tableau of size $2m$ fills a left-justified shape with
weakly decreasing row lengths by $1,\ldots,2m$ in increasing order
along rows and columns. Let $R_m$ be the number of such tableaux
with at most $d$ rows and even row lengths in the first model or
even column lengths in the second. Put $R_0=1$.

\begin{lemma}[Matching lattice]\label{basis}
The module $D_m^{\rm mod}$ is saturated of rank $R_m$ in the ambient tensor lattice.
\end{lemma}
\begin{proof}
We give the details to distinguish primitivity in the matching span from primitivity in the ambient tensor space.

First count all standard tableaux of size $2m$ with even row lengths, without a height restriction. Transpose to tableaux with even column lengths. Their rows occur in equal pairs. For a matching remove its pair $(a,b)$ with $b$ the largest letter, and form the tableau of the remaining letters recursively, starting with the empty tableau. Insert $a$ in the first row by replacing the leftmost larger letter and passing the replaced letter to the next row, continuing until the letter in hand appends at the end of a row. This follows the insertion in \cite[Algorithm~4]{Chauve}. The bumping position in the next row is weakly to the left of the previous one, since any entry below the bumped entry was larger. A replacement remains larger than its upper neighbour by row increase in the previous row, and smaller than its lower neighbour. The same position bound ensures that an appended cell respects the shape. This insertion is reversible from the new corner. Delete the corner and in each preceding row replace the rightmost smaller entry by the letter in hand, passing that entry upwards. Such a smaller entry exists at least in the column just left by the upward move. The position moves weakly right, so the new entry is smaller than its lower neighbour when that neighbour exists, and larger than its upper neighbour. These rules undo one another because entries to the right of a bumped letter exceed it.

The new cell must be in an odd row since before insertion the row lengths were paired. Place $b$ immediately below the new cell, restoring even column lengths. Conversely the largest letter in an even-column tableau is at the end of an even row. Removing it leaves the cell directly above it as a corner. Reverse insertion recovers $a$ and leaves paired row lengths. This proves the count by a bijection with matchings.

In the first model, for an even-row tableau $T$, pair columns $1,2$, then $3,4$, and so on. They have equal heights within each pair. Place the alternating sum of all bijections between their labels on each such pair, taking signs in increasing column order. Their product $t_T$ is an integral sum of formal matchings. To test these tensors use the coordinate word of a tableau $U$, which assigns to each letter its row number in $U$. On each column pair the coordinate of $t_T$ is a determinant of entries of the inverse Gram matrix. Nonvanishing requires distinct labels of the word within each column and the same set of labels in both columns. 
In the second model, for each even-column tableau $T$ take on
each column the Pfaffian matching sum over pairings,
signed by the permutation listing each pair in increasing order
and the pairs in increasing order of their first members.
The product over columns is $t_T$. It is alternating within
each column because reversing one pair reverses the inverse
form. The same coordinate word of $U$ must therefore give
distinct labels within each column for nonvanishing. On the
diagonal each column evaluates a principal initial Pfaffian of
even size in $J^{-1}$, a unit since exactly one pairing contributes.

In either model, for a prefix of the first $l$ letters, the count of word labels $\le i$ is therefore at most
\[
 \sum_{j}\min(i,\text{height of column }j\text{ of the prefix of }T).
\]
The left count is the number of cells in the first $i$ rows of the prefix of $U$, and the right side is the same count for $T$. Equality for every $i,l$ determines every successive row and forces $T=U$. In the first model the diagonal determinants are units by orthogonality as well. Ordering by any linear extension of these prefix inequalities gives a triangular minor with unit diagonal.

In temporary rank $2m$ with identity or standard alternating form this is a square minor of determinant $\pm1$, by the counting argument. The matrix factors over the integers through the formal matching basis, so the integral change from matchings to the $t_T$ is unimodular. In rank $d$ the columns of height $>d$ give zero by alternation. For the remaining tableaux the same minor is still invertible over $R$. This proves the rank and gives a left inverse on the ambient lattice by coordinate projection, hence saturation. The empty matching handles $m=0$.
\end{proof}

\begin{lemma}[Integral lift]\label{lift}
Suppose $T=T_y$ is a diagram operator on $2m$ slots given by one
variable input as above, evaluated at $y$. If $T$ has nonnilpotent
action on the image of $D_m$ in the reduced tensor space, it
yields a primitive return at loss zero. A sufficient condition is
that an operator in the corresponding integral model preserve
$D_m^{\rm mod}$, agree with $T$ modulo $p$ and have unit trace on
a stable subspace of $D_m^{\rm mod}\otimes_R\Q_p$.
\end{lemma}
\begin{proof}
Since $y$ is a sum of matchings, $T$ preserves $D_m$. For a stable
subspace in the model take its intersection with $D_m^{\rm mod}$. This lattice is saturated,
since membership in a subspace is preserved by division by $p$.
It has full rank in that subspace by clearing denominators. A unit
trace on it gives a nonnilpotent reduction, and saturation embeds
that reduction into the reduction of the model lattice. By
Lemma~\ref{basis} the latter embeds into the reduced tensor space.
There its image is exactly the span of the actual reduced matchings,
because the two inverse matrices agree modulo $p$.

Put $E=\lim_{k\to\infty} T^{k!}$ and $H=\lim_{k\to\infty}T^{k!-1}$
on the entire tensor power. Modulo each $p^a$ powers in the finite
endomorphism monoid are eventually periodic. The exponents in each
sequence are eventually constant modulo that period, so both limits
exist and $E^2=E=HT$. The diagram span is closed because paths reduce to
finitely many pairings of the indicated input and output positions
up to scalar loops, so the span is a continuous image of a finite
power of the compact ring $R$. Both limits are diagrams preserving
$D_m$. Their dependence on $y$ here is only through a fixed sum of
matchings. Nonnilpotence implies $E$ is nonzero on the image of
the reduced matchings. Choose $u\in D_m$ with $c=Eu$ nonzero
modulo $p$ in the ambient tensor space. The map sending $(y',c')$ to $H T_{y'} c'$
is linear in its variable tensor input and returns $Ec=c$ at $(y,c)$.
\end{proof}

\section{A congruence and its orthogonal average}
For a weakly decreasing list $\lambda=(\lambda_1,\ldots,\lambda_d)$
of nonnegative integers write $m_\lambda(x)$ for the sum of all
\emph{distinct} rearrangements of the monomial $x^\lambda$ in
$d$ variables. Zeros count towards the list length. Write
\[
 s_\lambda(x)=
 \frac{\det(x_i^{\lambda_j+d-j})_{i,j=1}^d}
      {\det(x_i^{d-j})_{i,j=1}^d}.
\]
The alternating numerator is divisible over $\Z$ by every
$x_i-x_j$ and hence by their product, the denominator.
The quotient is symmetric and homogeneous, with leading monomial
$x^\lambda$ of coefficient one in lexicographic order
$x_1>\cdots>x_d$, by taking the leading monomials of both
determinants. Thus these Schur polynomials form an integral basis
of symmetric polynomials by triangular elimination in each degree.

\begin{lemma}[Schur congruence]\label{schur}
For $\lambda_j=\lfloor(d-j)/q\rfloor$ one has
\[
                      s_\lambda\equiv m_\lambda\pmod p .
\]
\end{lemma}
\begin{proof}
For $d<p$ both sides equal one. For $d\ge p$, the exponents
$k_j=\lambda_j+d-j$ avoid $p-1$ modulo $p$. Writing $d-j=aq+b$ with
$0\le b<q$, gives $k_j=ap+b$.
Substitute $x_i=t+u_i$ in the first $p$ rows of the numerator
over $\F_p$. Extract the coefficient of
$u_1^0u_2^1\cdots u_p^{p-1}$. The last of these rows is zero,
since $\binom{k_j}{p-1}$ vanishes modulo $p$, as seen from
$(1+z)^{ap+b}=(1+z^p)^a(1+z)^b$. In the denominator the
Vandermonde factor for the first $p$ variables has exactly the
total degree of this coefficient and contributes a sign. The
other factors specialise to a nonzero polynomial in $t$ and
the remaining variables. Comparing numerator with denominator
times quotient gives
\[
                    s_\lambda(t,\ldots,t,x_{p+1},\ldots,x_d)=0
                    \quad\text{in characteristic }p .
\]

In a symmetric polynomial the contribution of exponents on the
first $p$ variables that are not all equal cancels in this
specialisation, by the cyclic action of order $p$. Equal exponents
$a$ contribute $t^{pa}$ and determine the original exponent list
once the remaining exponents are fixed. Thus vanishing excludes
each monomial having any exponent repeated at least $p$ times.
This includes the exponent zero. Among nonnegative exponent lists
with each multiplicity at most $q$, the $i$th smallest entry is at
least $\lfloor(i-1)/q\rfloor$. Our degree is the sum of these
lower bounds. Only rearrangements of $\lambda$ can remain, and
the leading coefficient is one.
\end{proof}

For a symmetric Laurent polynomial $f$ with integer coefficients
write $\mathcal I_d(f)$ for its integral on the eigenvalues of a
Haar-distributed real orthogonal matrix of size $d$, over both
components with total mass one. We use the classical formula
\cite[Theorem~1.2]{VV}, attributed there to \cite{Mac}. It gives
\begin{equation}\label{average}
          \mathcal I_d(s_\mu)=\mathbf1_{\text{all parts of }\mu
          \text{ are even}}\qquad(\mu_1\ge\cdots\ge\mu_d\ge0).
\end{equation}
In particular $\mathcal I_d$ takes integer values on integral
symmetric Laurent polynomials. Indeed multiply by a sufficiently
large even power of $x_1\cdots x_d$ to make a polynomial. The
multiplier is one on the orthogonal group, and integral Schur
expansion applies. This justifies reduction of \emph{integrals}
of congruent polynomials modulo $p$.

\begin{lemma}[Parity correction]\label{avg}
For the list of Lemma~\ref{schur} and any integer $k$, put
$a_j=\lambda_j-k$ and let $o$ be the number of odd $a_j$.
Write $e_o(x)$ for the elementary symmetric polynomial of degree
$o$, including $e_0=1$. Then
\[
        \mathcal I_d\big((x_1\cdots x_d)^{-k}m_\lambda e_o\big)
                     \equiv 1\pmod p .
\]
\end{lemma}
\begin{proof}
Replace $m_\lambda$ by $s_\lambda$ under the integral modulo $p$.
Multiplication by $e_o$ adds one to each exponent in an $o$-subset
of the columns of the numerator determinant and sums over such
subsets. This follows by expanding the determinant, as a permutation
carries subsets of the rows bijectively to subsets of the columns.
A collision of exponents gives zero. In the absence of collisions
their order remains strictly decreasing. Thus the surviving terms
are $s_{\lambda+\epsilon}$ with $\epsilon_j\in\{0,1\}$,
$\sum\epsilon_j=o$ and $\lambda+\epsilon$ weakly decreasing.
This is the vertical Pieri rule in $d$ variables.

After the determinant twist and an even shift to nonnegative parts,
\eqref{average} retains precisely those lists with every
$a_j+\epsilon_j$ even. There is a unique such choice, adding one
at each odd $a_j$. It preserves the order since rounding up to
the next even integer is monotone. The surviving integral is one.
\end{proof}

\section{From signed powers to a diagram}\label{proofA}
Choose
\[
   B=\left\lfloor\frac{d-1}q\right\rfloor,\qquad
   k=\left\lfloor\frac B2\right\rfloor,\qquad
   a_j=\left\lfloor\frac{d-j}q\right\rfloor-k .
\]
Let $m_s$ be the multiplicity of integer $s$ among these $d$ entries.
Each multiplicity is at most $q$, and $m_0=\min(q,d)$.
Write $o=\#\{j:a_j\text{ odd}\}$ and $N=\sum_j|a_j|$.
Then
\begin{equation}\label{cost}
 \frac{N+o}{2}=\sum_j\left\lceil\frac{|a_j|}{2}\right\rceil
             =\sum_{i\ge0}(d-(4i+1)q)_+=L(d).
\end{equation}
Indeed in increasing order the list starts at $-k$, ends at $B-k$,
and all entries except possibly the top value have multiplicity
$q$. For any $i\ge0$, the number in $[-2i,2i]$ is the smaller of
$d$ and $(4i+1)q$. If $B\le4i$, the interval contains all entries,
and if $B>4i$ it contains $4i+1$ full groups. Count the complements.

\subsection{The operator}
Allocate $N$ positions in cycles, one cycle of length $|a_j|$ for
each $a_j\ne0$. Mark one position in each cycle and let $\pi$ be
the product of these cycles. Use $o$ further positions as bystanders.
This gives $2L(d)$ positions in all. For a variable input $y'$
viewed by the metric as an endomorphism $X$ on $d$ slots perform
the following operations.
\begin{enumerate}
\item Trace out the slots with $a_j=0$. At each slot with $a_j<0$
take the partial transpose relative to $g$, meaning the adjoint
on just that factor under the tensor decomposition of the
endomorphism space.
\item Place the resulting operator on the marked positions in
their designated order and tensor with identities elsewhere.
Compose on the left with $\pi$, leaving the bystanders fixed.
\end{enumerate}
Write $T_{y'}$ for the result and $T=T_y$. Tracing is a contraction
and partial transpose exchanges two corresponding legs by the
metric. Hence this is a diagram with one variable input. In
particular $T$ preserves $D_{L(d)}$.

In the first model write $\widetilde T=T$. In the second use the
same cycle recipe, with the ordinary endomorphism $A_d$ as input,
ordinary partial trace, and adjoint $U^\dagger=J^{-1}U^tJ$ relative to $J$ in the negative
slots. Call this operator $\widetilde T$. It agrees with $T$
modulo two by equality of the Gram matrices there. It preserves the
matching span, since expanding the permutations and bending legs
using $J$ and its inverse gives matchings up to signs and scalar
loops. Let $W$ be the subspace of
$D_{L(d)}^{\rm mod}\otimes_R\Q_p$ alternating in the last $o$
positions. It is $\widetilde T$-stable. Alternation here is a
condition on a rational subspace, even when $p$ divides $o!$.

\begin{lemma}[Signed cycle trace]\label{trace}
In the first model put $\mathcal J_d=\mathcal I_d$. In the second
let $\mathcal J_d$ denote the normalized integral over the compact
symplectic group preserving $J$ inside the unitary group of degree
$d$. Then
\[
 \Tr(\widetilde T\mid W)=
 \left(\prod_{s\in\Z}m_s!\right)
          \mathcal J_d\big((x_1\cdots x_d)^{-k}m_\lambda e_o\big),
\]
where the finite product omits zero multiplicities.
\end{lemma}
\begin{proof}
The trace may be computed at the corresponding standard form over
$\C$. In the first model, after scalar extension to an algebraic closure of $\Q_p$
a change of basis takes $g$ to the identity form. The matching
span, the alternating subspace and all operations are transported
by this isometry. With either standard form the matrices, spanning
vectors and linear equations all have rational entries. Ranks,
intersections and traces commute with extension from $\Q$ to either
characteristic-zero field.

For the compact symplectic group the analogue of \eqref{average}
gives one if the parts occur with even multiplicities and zero
otherwise \cite[Theorem~1.1]{VV}. This is exactly the even-column
condition. The integral remains integer-valued on symmetric Laurent
polynomials as before, since the determinant on this group is one.
For either compact group the matching span equals the fixed
subspace. Indeed all matchings are fixed. The dimension of the latter
space is the trace of the averaging projection, namely
$\mathcal J_d(e_1^{2L(d)})$, where $e_1(x)=\sum_i x_i$.
The single-box rule proved in Lemma~\ref{avg} shows that
$e_1^{2L(d)}$ expands in Schur polynomials with multiplicities
counting standard tableaux by labelling successive added boxes in order.
The integration rule therefore gives exactly the dimension of the
matching span in Lemma~\ref{basis}.

Let $G$ belong to the corresponding compact group with eigenvalues $x_i$.
Averaging $G^{\otimes(N+o)}$ and projecting onto alternating
bystanders are commuting projections. Their product has image
$W$ in this model, so the trace is the integral of the trace
after composing $\widetilde T$ with these two factors. On the bystanders
the latter trace contributes the exterior character $e_o(x)$.
On the cycles, contracting the successive identity slots in the
trace multiplies the copies of $G$ around each cycle, giving
$G^{|a_j|}$ at the marked slot. Explicitly, expand the marked
operator as a sum of pure endomorphisms. For one marked factor
$U$ in a cycle of length $r$ the trace reads $\Tr(UG^r)$ by
summing the repeated matrix indices. Move the partial transposes
across this trace pairing. Since $G^\dagger=G^{-1}$, each
negative exponent now contributes $G^{a_j}$. Reinsert identity
matrices at all traced slots. The remaining trace is
\[
           \Tr\big(A_d(G^{a_1}\otimes\cdots\otimes G^{a_d})\big).
\]
In an eigenbasis the alternator has diagonal entry one at a word
of distinct letters and zero otherwise, by cancellation in the
stabiliser of a repeated letter. Thus this trace sums
$\prod_j x_{\sigma(j)}^{a_j}$ over all permutations $\sigma$.
Every distinct monomial occurs $\prod_s m_s!$ times, proving
the formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A}]
In the first model the integral of Lemma~\ref{trace} is one
modulo $p$ by Lemma~\ref{avg}. In the second, $p=2$ and $d$ is
even. The parts of $\lambda$ are $d-1,d-2,\ldots,0$, and $o=d/2$.
Replace $m_\lambda$ by $s_\lambda$ modulo two and omit the twist
since the determinant is one. By the vertical rule, adding one
to each of $o$ distinct parts produces even multiplicities exactly
once. Indeed the first and second parts must become equal, then
the third and fourth, and so forth. The only choice adds to each
even-numbered part. Thus the integral is again one modulo $p$.
Every $m_s$ is less than $p$, so the trace is a unit. The integral lift of Lemma~\ref{lift}
and the cost \eqref{cost} give the upper bound, and
Lemma~\ref{edge} gives equality. The sum has $d/(4q)+O(1)$ positive
terms with difference $-4q$, giving the asymptotic. For $d=11$
at three the list in decreasing order is
$(3,2,2,1,1,0,0,-1,-1,-2,-2)$, with $N=15$ and $o=5$.
The trace is congruent to $2^5\equiv2\bmod3$, so ten pairs suffice.
The lower bound with $n=2$ is $22-12=10$.
\end{proof}

\section{Loss of precision}\label{loss}
\begin{lemma}[Change of rank]\label{change}
Let $t$ be a multiple of $p$, $0\le t<d$, and $d'=d-t$.
Use the diagram of the signed cycle construction in rank $d'$,
but evaluate it in rank $d$ at $A_{d'}$ on the $d'$ designated
slots. This operator $U$ has nonnilpotent reduction on the matching
span in rank $d$ at $m=L(d')$.
\end{lemma}
\begin{proof}
Take a perfect orthogonal summand of rank $d'$. In the first model
take the first $d'$ basis vectors. In the case of alternating
reduction, $d'$ is even since $p=2$ divides $t$. The first $d'$
lifts of the ordered symplectic basis have invertible Gram matrix
modulo two and therefore span such a summand. Orthogonal projection
in all $2m$ factors maps each matching in rank $d$ to its namesake
in rank $d'$, giving a surjection between the images of matchings
in the two reduced tensor spaces. On a matching
the evaluation of the operator is a sum of matchings with integer
coefficients and a scalar $d$ for each closed loop. This follows by
expanding $A_{d'}$ as a sum of permutations and cancelling adjacent
form and inverse form. In rank $d'$ the same expansion differs
only by the value $d'$ of a loop. The two loop values agree
modulo $p$. Thus projection intertwines the reductions on the
matching spans. The operator in the quotient is nonnilpotent by the
proof of Theorem~\ref{A}, so $U$ has the same property.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B}]
The lower bound follows from Lemma~\ref{edge}. For $m=0$
the complete trace gives $d!$. Conversely every complete diagram
on the two volumes vanishes or contracts all $d$ legs across,
giving $\pm d!$ up to closed loops. This proves the scalar criterion.
If $d\le t_b$, the scalar construction suffices. Otherwise set
$t=t_b$, $d'=d-t$. Let $P$ denote tracing out $t$ slots in
the endomorphism description of the supplied tensor. Then
\[
                            P(A_d)=t!\,A_{d'} .
\]
Indeed one partial trace of $A_r$ gives $(d-r+1)A_{r-1}$.
A singleton in the permutation contributes $d$, and inserting
the traced letter after any other one reverses the sign.
Multiplication gives the formula.

Write $U_X$ for the operator in Lemma~\ref{change} with marked
input $X$ instead of $A_{d'}$. By that lemma and the lifting
argument of Lemma~\ref{lift} there exist a fixed integral diagram
$H$ and a primitive state $c$ with $H U_{A_{d'}} c=c$. Here $H$
is obtained from powers of the fixed diagram $U_{A_{d'}}$.
Consequently the integral operation
\[
               (X,c')\longmapsto (p^b/t!)\,H U_{P(X)}c'
\]
returns $p^b c$ at $X=A_d$, proving the upper bound. If $b<p$,
the factorial of $pb$ has valuation $b$, and the factorial of
$p(b+1)$ has larger valuation. Thus $t_b=pb$ and the two bounds
agree.
\end{proof}

\begin{introcorollary}[An additional exact range]\label{C}
For arbitrary $b\ge0$ and $d\le t_b+5q$,
\[
                   M_p(d,b)=(d-t_b-q)_+ .
\]
\end{introcorollary}
\begin{proof}
In the one-step edge count there are at least $(d-m)_+$ edges
between the two vertices, so $v_p(((d-m)_+)!)\le b$. The largest
integer $r$ with $v_p(r!)\le b$ is $t_b+q$, since valuations change
only at multiples of $p$. This gives the claimed lower bound.
The upper bound of Theorem~\ref{B} is the same in this range.
\end{proof}

\subsection{A finite lower bound retaining every factorial valuation}
The first two vertices of the iterated diagram in Lemma~\ref{edge}
have at least $(d-m)_+$ edges between them just after the first
step. These edges remain present under further composition.
We keep this constraint as well as the total number of edges.

For integers $K\ge1$ and $E\ge z\ge0$ initialise $S_0=E$,
$z_0=z$. Recursively put
\[
 z_{j+1}=\lfloor z_j/p\rfloor,\qquad
 S_{j+1}=\max\left\{z_{j+1},
               \left\lceil\frac{S_j-Kq}{p}\right\rceil\right\},
 \qquad C_{p,K}(E,z)=\sum_{j\ge1}S_j .
\]
Since $z_j\le S_j$ and $K\ge1$, one has
$S_{j+1}\le\lfloor S_j/p\rfloor$. Thus the sum is finite.

\begin{lemma}[Factorial allocation]\label{allocation}
For nonnegative integers $e_1,\ldots,e_K$,
\[
 \min_{\sum_i e_i\ge E,\ e_1\ge z}\sum_i v_p(e_i!)
                     =C_{p,K}(E,z).
\]
The minimum can be attained with $\sum_i e_i=E$.
\end{lemma}
\begin{proof}
Set $u_i=\lfloor e_i/p\rfloor$. Then $u_1\ge z_1$ and
$\sum_i u_i\ge S_1$, since at most $Kq$ units can be assigned
as remainders. Moreover $v_p(e_i!)=u_i+v_p(u_i!)$ by taking
the multiples of $p$ in the factorial. Iterating proves the lower
bound.

For equality use induction on $E$, with the all-zero choice
at $E=0$. For $K=1$ take $e_1=E$, since the recursion is just
successive division by $p$. For $K\ge2$ take an optimal list of
quotients $u_i$ with sum $S_1$ and $u_1\ge z_1$, available by
induction. We need remainders in $[0,q]$ of sum $w=E-pS_1$,
which lies in $[0,Kq]$. If $S_1=z_1$, then $w\ge z-pz_1$.
Otherwise the ceiling in the recursion gives
$w\ge Kq-(p-1)\ge q$. Thus in both cases the first remainder can
be $\min(q,w)$, ensuring $e_1\ge z$, and the rest fit in the other
$K-1$ places. The resulting list has the required total and cost.
\end{proof}

For $n\ge1$ put $K_n=\binom{2n}{2}$ and define
\[
 \beta_n=\min\{m\in\Z_{\ge0}:
 C_{p,K_n}((nd-m)_+,(d-m)_+)\le nb\}.
\]
The defining cost is nonincreasing in $m$ by Lemma~\ref{allocation}
and vanishes at $m=nd$.

\begin{prop}[Refined bound]\label{refined}
For every loss $b$,
\[
 M_p(d,b)\ge\max_{n\ge1}\beta_n
 \ge\max\{L(d-pb),(d-t_b-q)_+\}.
\]
It suffices to use $n=1$ and those $n$ with $(2n-1)q<d$.
\end{prop}
\begin{proof}
Number the edge classes in Lemma~\ref{edge} starting with the
pair of vertices from the first step. Their multiplicities
satisfy the two constraints of Lemma~\ref{allocation} and their
total factorial valuation is at most $nb$ for a term witnessing
the return. This proves the first inequality. For $n=1$ one
recovers $\beta_1=(d-t_b-q)_+$. Keeping just the first quotient
in the recursion gives $nd-m\le K_nq+pnb$ for feasible $m$,
proving the remaining inequality by maximisation.
When $(2n-1)q\ge d$, the total requirement is at most $K_nq$,
so $S_1=z_1$ and all subsequent $S_j$ equal $z_j$. The cost
is $v_p(((d-m)_+)!)$, at most $b$ when $m=\beta_1$.
Hence $\beta_n\le\beta_1$ in this case.
\end{proof}

The optimisation is exact for its two numerical constraints.
It omits incidence requirements at individual vertices and possible
cancellation among contractions.

\begin{prop}[Strict improvement]\label{family}
For every odd prime $p$ take $b=3p-2$ and
$d=5q+p(3p-1)+1$. Then
\[
 L(d-pb)=4q+2p+2,\qquad \beta_1=4q+3p+1,\qquad
 \beta_2=\begin{cases}19&p=3,\\4q+4p+2&p\ge5.\end{cases}
\]
\end{prop}
\begin{proof}
Here $d-pb=5q+p+1$ has two positive summands in $L$.
Also $t_b=p(3p-4)$, since
$v_p((pa)!)=a+\lfloor a/p\rfloor$ at $a=3p-4,3p-3$
and these costs are respectively at most $b$ and greater than $b$.
This gives $\beta_1$. In two steps the budget is $2b=6q+2$
and $K_2=6$. For $p\ge5$ at $m=4q+4p+2$ the total requirement
is $6q(1+p)$ and $z_1=3p-5$. Thus $S_1=6q$, $S_2=2$ and
$S_3=0$. Decreasing $m$ by one gives $S_1=6q+1$ and
$S_2\ge2$, which exceeds the budget in total. At $p=3$ the
successive positive quotients at $m=19$ are $13,1$ and at
$m=18$ they are $14,1$. The budget is $14$.
\end{proof}

\section{A cyclic obstruction at arbitrary loss}\label{cyclic}

Write $f(t)=v_p(t!)$ for $t\ge0$ and put
\[
 B(s)=C_{p,4}(s_+,0),\quad
 J(m)=\min_{0\le a,c\le \min(d,m)}
       \{f(d-a)+f(d-c)+2B(a+c-m)\},
\]
where $a,c$ are integers. Thus $B$ is the minimum factorial cost
of four classes of nonnegative integers of total size at least $s$.
It is nondecreasing. The following test remembers an alternating
tensor at the boundary of each iteration. Its proof works on the
actual tensor lattice, without assuming independence of the
matching tensors.

\begin{introtheorem}[Cyclic bound]\label{cyc}
For every return of loss $b$ on $2m$ positions one has
$J(m)\le 2b$. In particular
\[
 M_p(d,b)\ge \max\{\max_n\beta_n,\ \min\{m\ge0:J(m)\le2b\}\}.
\]
The second minimum is finite since $J(2d)=0$.
\end{introtheorem}

\subsection{One remaining alternator}
Identify an alternator with its matching tensor via the form.
For $0\le r\le\min(d,m)$ let $H_r$ be the span of all position
permutations of $A_r\otimes\gamma^{\otimes(m-r)}$.
In particular $H_0=D_m$. We need no direct sum decomposition.
The operator $T$ below acts by $T(c)=F(y\otimes c)$.

\begin{lemma}[Transition]\label{trans}
For each $r$ one has
\[
 T(H_r)\subseteq
 \sum_{0\le a\le r}\ \sum_{0\le z\le\min(d,m)}
 p^{w(r,a,z)}H_z,
\]
where the exponent is
\[
 w(r,a,z)=f(d-z)+f(d-a)-f(d-r)+B(a+z-m).
\]
\end{lemma}
\begin{proof}
It suffices to take a single matching diagram applied to a
generator. Collapse metric paths by duality, including paths through
the $m-r$ auxiliary pairs. Closed metric loops give the integral
scalar $d$. There remain the old $A_r$ and the new $A_d$, with each
of their legs connected to another leg or to an output. A contraction
within one half of either alternator is zero by symmetry, also at
two since the lattice is torsion free. Order the other internal
contractions first, using permutations within each half at the cost
of a sign. Let $u$ be their number in the old alternator and $t$
in the new one. By the partial trace formula in Section~\ref{loss}
we obtain
\[
 a=r-u,\qquad D=d-t,\qquad
 \frac{(d-a)!}{(d-r)!}\,t!\ (A_a, A_D),
\]
where the pair in parentheses denotes the two remaining tensors
with their connecting edges still prescribed.

Let $e_{kl}$ count edges from half $k$ of $A_a$ to half $l$ of
$A_D$ for $k,l\in\{1,2\}$ and let $s=\sum e_{kl}$.
Exactly $2a+2D-2s$ remaining legs run to outputs, hence
$s\ge a+D-m$. Expand only $A_a$ as the signed sum of bijections
of its halves. Any bijection that further joins two legs within
one half of $A_D$ gives zero. For a surviving bijection let $i$
count its connections between classes $11$ and $22$, and $j$
those between classes $12$ and $21$. These are all further internal
contractions of $A_D$. After tracing them the remaining alternator
has size $z=D-i-j$. Its legs all reach distinct outputs, and the
other outputs are matched. In particular $0\le z\le\min(d,m)$.
The combined scalar from both sets of traces on the new tensor
is $(t+i+j)!=(d-z)!$, up to sign.

To count identical terms, permute the $A_a$ endpoints in each
of the four edge classes, leaving the other endpoints in $A_a$
fixed. The induced action on bijections changes their signs by
the product of the four permutation signs. Moving the permutations
along the edges to $A_D$ produces the same sign a second time,
by alternation within its halves. Thus the signed contributions
are constant on each orbit. The stabiliser fixes every endpoint
matched to a fixed endpoint. On the two sets of internal connections
it consists of paired permutations of the $i$ and $j$ connections,
of order $i!j!$. The size of the orbit is therefore
$\prod_{k,l} e_{kl}!/(i!j!)$.

By integrality of binomial coefficients,
$f(e_{11})-f(i)\ge f(e_{11}-i)$ and
$f(e_{12})-f(j)\ge f(e_{12}-j)$.
The other two classes may be retained. These four reduced sizes
sum to $s-i-j\ge a+z-m$, so the orbit size has valuation at least
$B(a+z-m)$. Together with the internal traces this proves the
assertion, including the empty alternator cases.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cyc}]
Start with $r_0=0$ and iterate Lemma~\ref{trans} $n$ times.
In a given term of the resulting inclusion write $r_i$ for the
new size and $a_i\le r_{i-1}$ for the old size after internal
contractions at step $i$. The sum of the exponents is
\[
 f(d-r_n)-f(d)+
 \sum_{i=1}^n\bigl(f(d-a_i)+B(a_i+r_i-m)\bigr).
\]
Replace $r_i$ by $a_{i+1}$ in the first $n-1$ occurrences of $B$,
decreasing or preserving the sum. Split each internal factorial
cost equally between its two neighbours and drop the unused
nonnegative end terms. The sum is at least
\[
                         -f(d)+(n-1)J(m)/2.
\]
Every term belongs to $D_m$ after the indicated power of $p$ is
removed. For a primitive returning state $c$, the ambient valuation
of $T^nc=p^{nb}c$ is exactly $nb$. Therefore
$nb\ge -f(d)+(n-1)J(m)/2$. Divide by $n$ and pass to the limit.
\end{proof}

The two-variable minimum is exact for this relaxation of the
transition problem. Indeed the alternating sequence of the two
minimising sizes, taking the full previous size at each transition,
has average cost $J(m)/2$, up to a bounded initial contribution.
There is no assertion that those transitions are realised by a
common diagram or even by nonzero orbits.

\subsection{An infinite exact range beyond the first break}
For a nonnegative integer $t$ let $[t]_{p^2}$ denote its least
nonnegative residue modulo $p^2$.

\begin{introtheorem}[Higher factorial losses]\label{high}
Let $p\mid t$, $t\ge p^2$, and let $b=f(t)$. If
\[
       1\le k\le\min\{4q,p+[t]_{p^2}\},\qquad d=t+5q+k,
\]
then
\[
        M_p(d,b)=4q+2k,\qquad \max_n\beta_n\le4q+2k-1 .
\]
\end{introtheorem}
\begin{proof}
One has $t_b=t$, and $L(d-t)=4q+2k$ by the restriction $k\le4q$.
Theorem~\ref{B} supplies the upper bound. Put $m=4q+2k-1$.
Failure at this $m$ suffices, since any return can be padded by
one more copy of $\gamma$ carried through unchanged. This preserves
primitivity because $\gamma$ has a unit coordinate.

Put $r=d-t-q=4q+k$, $x=r-a$ and $y=r-c$ for a pair in $J(m)$.
Then $x,y\ge1-k$. Since
\[
 d-a=t+q+x\ge t+p-k\ge t-[t]_{p^2},
\]
the floors at every level $p^j$ with $j\ge2$ in Legendre's formula
are at least those at $t$. At the first level the difference is
$\lceil x/p\rceil$. Thus $f(d-a)\ge b+\lceil x/p\rceil$,
and likewise for $c$. The four-class cost is at least
$\max(0,\lceil(1-x-y)/p\rceil)$ since $a+c-m=4q+1-x-y$.
For $v=x+y$ the excess over $2b$ is at least
\[
           \lceil v/p\rceil+2\max(0,\lceil(1-v)/p\rceil)\ge1.
\]
For $v\ge1$ the first term suffices. For $v\le0$ the sum of
the two ceilings is at least one. This proves the lower bound.

To see that the earlier allocation bound misses this value,
the case $n=1$ gives $\beta_1=r\le m$. For $n\ge2$, place
$t+q$ in $n$ of the $K_n$ classes including the first, and $q$
in all the others. The deficit from $nd-m$ is
\[
 (6-2n)nq-4q+(n-2)k+1\le1
\]
by $k\le4q$ and $n\ge2$. If needed, write $[t]_{p^2}=ph$
with $0\le h\le q$. Reduce the second large class to $t-ph-1$.
This saves at least $h+2$ units of valuation since the removed
interval contains $h+1$ multiples of $p$, one divisible by $p^2$.
It frees $p(h+1)$ units of size. Add $h+2$ blocks of size $p$
to the small classes with at most $q$ blocks per class. This is
possible since $K_n-n\ge4$ and $h+2\le4q$. Each block costs
one unit of valuation as the final sizes are at most $p^2-1$.
The gain in total size is $p$, the first class still satisfies
the constraint, and the total cost is at most $nb$.
This gives $\beta_n\le m$ for all $n$.
\end{proof}

\begin{introcorollary}[A skipped factorial valuation]\label{gap}
Let $b=p$, $1\le k\le p$ and $d=p^2+5q+k$. Then
\[
 \max_n\beta_n=5q+k+1,\qquad
            5q+2k+1\le M_p(d,p)\le4q+2p+2k .
\]
\end{introcorollary}
\begin{proof}
Here $t_b=p^2-p$ since $f(p^2-1)=p-1$ and $f(p^2)=p+1$.
Thus $r=\beta_1=d-p^2+1=5q+k+1$. To check the other $\beta_n$
at $m=r$, the total required is $nd-r$. For $n\ge2$ one has
$nd-r\le np^2+K_n q$, since
$n(6-2n)q+(n-1)k\le 5q+1$ for $k\le p$.
For $n=2,3$ this follows by substitution, and the left side
decreases for $n\ge3$. In the allocation recurrence $S_1\le np$,
$z_1=p-1$ and $np\le K_nq$, so $S_2=0$. This proves the first
equality.

Use now $m=r+k-1$, $x=(r-a)_+$ and $y=(r-c)_+$.
For $a>r$ we still have $d-a\ge p^2-k\ge p^2-p$.
For $a<r$ the factorial passes through the double jump at $p^2$.
In either case
\[
 f(d-a)\ge p-1+\mathbf1_{x>0}+\lceil x/p\rceil ,
\]
with the same bound for $c$ in terms of $y$.
Also $B(a+c-m)\ge\max(0,\lceil(p+1-x-y)/p\rceil)$.
If $x+y=0$ this last bound is two. If $1\le x+y\le p$ it is
at least one and the two factorials together cost at least $2p$.
For $x+y>p$ the factorials alone cost at least $2p+1$.
Hence $J(m)>2p$ in every case. Padding and Theorem~\ref{cyc}
give the lower bound. The upper bound is $L(5q+p+k)$ since
$p+k\le4q$.
\end{proof}

\subsection{Relation to the Brauer algebra}
A diagram with the two sides bent into inputs and outputs is a
Brauer diagram, with each closed loop evaluated at $d$.
The conjecture of Lehrer and Zhang on generators of the
annihilator over fields of characteristic different from two
was proved by Hu and Xiao \cite{HX}, extending \cite{LZ}.
Their question concerns the kernel of the tensor representation.
Here $A_d$ acts nontrivially, and we measure the integral divisibility
of its returns. The two problems share the signed matching
relations. A field-level generator theorem alone does not compute
the valuations in Lemma~\ref{trans}. In particular no claim about
a new solution of their conjecture is made.

\section{Two exact families at skipped losses}\label{transfer}

\begin{introtheorem}[Divided transfer at three]\label{divided}
Let $u$ be any positive integer and $k\in\{1,2\}$. Set
\[
 p=3,\qquad t=9u-1,\qquad d=t+11+k,\qquad b=f(t)+1 .
\]
Then
\[
                 \boxed{ M_3(d,b)=11+2k. }
\]
In particular $M_3(20,3)=13$ and $M_3(21,3)=15$.
\end{introtheorem}
The factorial skips the value $b$ because $f(t+1)\ge f(t)+2$.
Here $t_b=t-2$ and $L(d-t_b)=14+2k$. Thus tracing out a
multiple of three and applying the lossless construction is
strictly suboptimal, by three pairs in each family.

\begin{proof}[Lower bound]
Write $r=11+k$ and test $m=r+k-1$. For $0\le a\le m$ put
$x=(r-a)_+$. Then
\[
 f(d-a)\ge f(t)+\mathbf1_{x>0}+\lceil x/3\rceil .
\]
Indeed if $a\ge r$ the argument of $f$ is $t$ or $t-1$,
with the same valuation. If $a<r$, count multiples of three
starting with $t+1$, which is also divisible by nine. For
$c$ put $y=(r-c)_+$. The four-class cost satisfies
$B(a+c-m)\ge\max(0,\lceil(4-x-y)/3\rceil)$.
If $x+y=0$ this is at least two. If $1\le x+y\le3$
there is at least one unit of this cost and at least two extra
units in the two factorials. If $x+y>3$ the factorials alone
provide at least three extra units. In every case $J(m)>2b$.
Theorem~\ref{cyc} and padding prove the claim.
\end{proof}

\subsection{A small transfer with one nonzero residue eigenvalue}
Use now $m=11+2k$. We shall describe a fixed diagram with
one marked $A_r$ in rank $d$. In matching coordinates its matrix
is independent of the choice of the perfect form. Indeed the
expansion of an alternator and composition of pairings use
only signs and powers of $d$. Matchings are independent in
rank $d\ge m$ by assigning distinct letters to their pairs
in an orthogonal basis, with the resulting diagonal entries
units. The same test detects primitivity. We may therefore
compute the matrix with identity Gram matrix.

Divide the $2m$ tensor slots, in order, into blocks
\[
\begin{array}{c|rrrrrrr}
 \text{block}&A&B&C&D&E&F&Z\\ \hline
 \text{length}&4+k&7&2&2&k&k&7+k .
\end{array}
\]
Let $W$ be the submodule of $D_m$ alternating separately in
each block. A matching within a block has zero coefficient
by its stabilising transposition. The other matching orbits
under permutations within blocks correspond to symmetric
zero-diagonal tables of nonnegative integers with the given
row sums, the entries counting pairs between blocks.
The stabiliser acts by simultaneous permutations on both ends
of each family of parallel edges and has total sign one.
Thus a basis of $W$ is given by the signed orbit sums, counting
each distinct matching once. In the representative of a table
order each block by increasing partner block and match parallel
families in order. Use coefficient one for this representative.
Evaluation on its coordinate word, obtained by giving distinct
letters to distinct pairs, reads off exactly that basis coefficient.

For a tensor $v$ write $v(A,B,C,D,E,F,Z)$ for a coordinate,
with blocks now denoting lists of letters. Concatenation inside
a block is denoted by juxtaposition. For two lists $X,Y$ of
equal length let $\delta[X,Y]=\det(\mathbf1_{X_i=Y_j})_{ij}$.
Define the diagram $T$ by
\begin{equation}\label{transfermatrix}
 (Tv)(A,B,C,D,E,F,Z)
 =\sum \delta[A\,j\,n,B\,i\,l\,s]\,
          v(iCE,jD,l,n,F,s,Z),
\end{equation}
where $i,j,l,n,s$ range over lists of lengths $2,5,2,2,k$.
The determinant has size $r$ and is a single $A_r$ with some
legs bent by the metric. All remaining edges are identities.
Blocks $A,B$ of the output are alternating by the determinant.
Each other output block is carried as a whole into one input
block. Hence $T(W)\subset W$.

Set $P=2!\,5!\,2!\,2!\,k!$. Each of the five lists being summed
over must have distinct letters in a nonvanishing term.
Permuting a list changes both signs together, so the sum may
be restricted to increasing lists after division by $P$.
Consequently $U=T/P$ preserves $W$ integrally, as its coordinates
at the test words are integral. This division is used for the
eigenvalue calculation only. In the final operation $T$ is
undivided.

\begin{lemma}[Finite certificate]\label{certificate}
The characteristic polynomial of $U$ on $W$ modulo three is
\[
 \begin{cases}
 X^{707}(X+1)&k=1,\\
 X^{4025}(X+2)&k=2 .
 \end{cases}
\]
\end{lemma}
\begin{proof}
We give the complete reduction to two small computations.
At each representative coordinate both $A$ and $B$ have
distinct letters internally. Let $h$ be the number they share.
In order for the determinant to be nonzero, the concatenated
list $ils$ must have set $(A\setminus B)\cup S$ and $jn$ must
have set $(B\setminus A)\cup S$, where $S$ is a common set
of $h$ letters outside $A\cup B$. This follows by equating
the two sets of indices of the determinant, requiring distinct
entries in each.

Among the $m$ test letters there are $k+h$ outside $A\cup B$.
Choose any subset of those of size at most $h$. If $a$ more
letters are needed to complete $S$, use the first $a$ fresh
letters and weight the result by $\binom{d-m}a$. Permuting
fresh letters does not change a coordinate. Here $a\le h\le6$.
As $d-m=t-k\equiv8-k\bmod9$, this coefficient modulo three is
$\binom{8-k}a$ modulo three, by
$(1+X)^9\equiv1+X^9\bmod3$. This is the only dependence on
the varying rank.

Partition each of the two resulting sets into its ordered
sublists of the prescribed lengths, increasing within each.
The determinant contributes the product of the signs of
the orders of its two index lists relative to increasing order.
At the corresponding input word reject a repetition in any
block by alternation. Every letter with positive multiplicity
occurs twice or four times, since an active letter appearing once
in the output remains once in the active input, while a letter
used twice there either disappears or is replaced by two copies
of a member of $S$. The other letters are carried along.
For each letter used twice pair its two occurrences. For each
used four times enumerate the three pairings independently.
Each resulting matching contributes to the column of its table
with the sign of the permutation from the representative.
To recover the sign, sort each block by partner block, then
for parallel pairs sort the earlier block by the position of
the partners in the later block. These permutations restore
the representative. This completes the entry rule.

The program \texttt{transfer.cpp} implements these steps.
Delete an index whenever its current row or column is zero,
recording a factor $X$ by determinant expansion. Iterate until
neither operation applies. The resulting data, with the number
of nonzero entries recorded before deletion, are
\[
\begin{array}{c|rrrcl}
 k&\rk W&\text{entries}&\text{size left}&
 \text{rank left}&\text{polynomial left}\\\hline
 1&708&16396&109&10&X^{108}(X+1)\\
 2&4026&115523&209&15&X^{208}(X+2).
\end{array}
\]
The last two columns are computed over $\F_3$ in
\texttt{spectrum.py}. The script also verifies the simple
nonzero root by powering the matrix. Reinstating the powers
of $X$ gives the claim.
\end{proof}

\subsection{Independent check of the trace}
At $u=1$ the signed-cycle calculation of Lemma~\ref{trace}
also checks the two trace residues. Use exponents with
multiplicities $8,5,2,2,2,k$ at $0,-1,1,-2,2,3$, respectively,
and take the exterior character on $7+k$ bystanders.
The blocks $C,D$ are the intermediate slots on the two groups
of length-two cycles and $E,F$ are intermediate on the
length-three cycles. The operator on these cycles has image,
after at most three iterations, alternating in every indicated
block since the active outputs are alternating and each delay
uses whole sublists. Its trace on alternating bystanders thus
equals the trace on the fully block-alternating subspace.
The determinant in \eqref{transfermatrix} switches the second
list from $(i,l,s,B)$ to $(B,i,l,s)$, contributing
$(-1)^{7(4+k)}$. The factors $8!$ and $P$ cancel after undoing
the initial partial trace and the block multiplicities.
Using the alternant extraction in Section~11, the two averages
before this sign are $1927$ and $1630$, giving residues two and
one after the sign. The script \texttt{trace\_test.py} performs
this additional check. The trace alone does not show simplicity.

\begin{proof}[Upper bound in Theorem~\ref{divided}]
The simple nonzero root lifts by Hensel's lemma to an eigenvalue
$\lambda\in\Z_3^\times$ of $U$ over $\Q_3$. Choose an eigenvector
in $W\otimes\Q_3$ and scale it until its coordinates in the
orbit-sum basis are integral with at least one unit. Its ambient
primitivity follows from the test coordinates. In a general
perfect symmetric form the same matching coefficients and
the same diagram give the same eigenvalue for $T$, namely
$P\lambda$, by the form-independence explained above.

First trace out $t$ slots from $A_d$, yielding $t!\,A_r$.
Then perform \eqref{transfermatrix} with this marked input.
Its eigenvalue on our state is $t!P\lambda$. Since $v_3(P)=1$,
multiplication of the diagram by the unit $3^b/(t!P\lambda)$
proves the return. In particular no divided alternator or
nonintegral operation is used.
\end{proof}

\section{An exact decision procedure at arbitrary loss}\label{decision}
We separate the finite decision question from a closed formula
for the minimum. A semialgebraic set over $\Q_p$ here means a
Boolean combination of polynomial equations and conditions that
a polynomial value is an $n$th power in $\Q_p^\times$.

\begin{introtheorem}[Uniformity at fixed width]\label{uniform}
For fixed $p,m$, there is an effectively constructible
semialgebraic set $\mathcal R_{p,m}\subset\Q_p^2$ such that for
every $d\ge2m$ with $d\ge1$ and every $h\ge0$,
\[
 M_p(d,f(d-m)+h)\le m\quad\Longleftrightarrow\quad
                   (d,p^h)\in\mathcal R_{p,m}.
\]
For fixed integers $\alpha$ and $u>0$, on ranks
$d=\alpha+up^n\ge\max(1,2m)$ this test is a finite Boolean
combination of linear inequalities and linear congruences
in the two nonnegative integers $n,h$.
\end{introtheorem}
\begin{proof}
By padding, the left side is equivalent to a return at exactly
$m$ auxiliary pairs. We give an explicit compression of all
one-step actions. Take a single diagram without free scalar
loops. Contracting two legs in one half of $A_d$ gives zero.
If $d-r$ edges run between its halves, first trace those edges.
Up to sign the resulting operator uses
$(d-r)!\,A_r$ with each of its $2r$ legs connected to one of
the $4m$ input and output slots. In particular $0\le r\le2m$.
There are only finitely many remaining templates, depending
on $m$ alone. Conversely all are available by tracing as above.

On a matching input collapse paths through its pairs. Loops
produce powers of $d$. Each new contraction between halves
decreases $r$ by one and contributes the next partial-trace
factor. Contractions within one half give zero. If $2z$ marked
ends reach outputs, then $z\le m$, and up to sign and a power
of $d$ the result is $(d-z)!\,A_z$ with extra output pairings.
After dividing the action by $(d-m)!$ the residual scalar
factor is the integer polynomial
\[
                   \prod_{i=z}^{m-1}(d-i).
\]
Thus in the matching basis the divided actions have matrices
$U_j(d)$ with integer polynomial entries independent of the
rank and of the form. Matchings are independent and detect
primitivity also at two for $d\ge2m$. Indeed the square
unimodular change of basis and unit triangular minor in
Lemma~\ref{basis} cover all tableaux in this range. For
alternating reduction use equality of the matching columns
with their auxiliary model modulo two. The empty matching
is included.

Take as free variables $x,y\in\Q_p$. The desired set is defined
by existence of coefficients $a_j\in\Z_p$ and a vector $c$
of matching coefficients in $\Z_p$ with a unit entry and
\[
                     \sum_j a_j U_j(x)c=y c .
\]
At $x=d$ and $y=p^h$ this is precisely the return equation
after absorbing the unit part of $(d-m)!$ into the coefficients.
All the integral restrictions are first-order in the field.
For odd $p$, membership of $z$ in $\Z_p$ is equivalent to
$1+pz^2$ being a square. At two use $1+8z^2$, which is a
unit square for integral $z$, is $3$ modulo eight if
$v_2(z)=-1$, and has odd negative valuation for smaller
valuations. Unit membership uses also the inverse.
Apply Macintyre's quantifier elimination
\cite{Macintyre} in its effective form \cite[Section~5]{Dub}.
This proves the first assertion. The size of the formula before
elimination is bounded in terms of $p,m$ alone.

After substitution each rational polynomial in the resulting
test is a finite sum of terms $c\,p^{an+bh}$ with rational
constants. Discard zero terms. Order their valuations by
linear inequalities. For a power test of exponent $l$ put
$C=2v_p(l)$, using $C=0$ for an equality test. If the
least valuation is separated from the next by more than $C$,
the sum is nonzero and its ratio to the leading term is an
$l$th power by Hensel's lemma. Power membership of the leading
term depends on a fixed unit test and a linear congruence.
Otherwise the difference between the first two valuations
has one of $C+1$ values. In each case combine the first two
terms exactly, since the ratio is a fixed rational number,
and repeat on fewer terms. This terminates, treating also a
single term and the zero sum. The lower bound on $d$ is a
lower bound on $n$. This proves the second assertion.
\end{proof}

\begin{introcorollary}\label{algorithm}
For any given prime, rank, loss and perfect symmetric form,
the minimum is decidable. The form need only be specified by
the type of its reduction at two.
\end{introcorollary}
\begin{proof}
For fixed $d$ use the finite matching spanning list and all
pairing diagrams on the prescribed slots. On evaluating at a
matching the coefficients are integers independent of the form.
The equality of two matching combinations over $\Q_p$ can be
tested by their ordinary tensor coordinates at the identity form
over $\Q$, since an isometry over the algebraic closure identifies
the relations for every perfect form. For primitivity use the two
types of reduced matching matrices at two, and the identity form
at odd primes, where all perfect symmetric forms become isometric
over an algebraic closure of the residue field. These tests are
finite systems of polynomial equations and unit conditions in
the coefficients, hence decidable by the same elimination.
Theorem~\ref{B} supplies a finite upper bound on $m$.
This does not give a practical complexity bound or a closed
expression for all losses.
\end{proof}

\section{An adaptive two-step obstruction}\label{adaptive}

The cyclic test can admit transitions which cannot repeat without
extra loss. We keep the \emph{unexpanded} new alternator for one
additional application whenever the ordinary test is critical in a
specified direction. This gives a stronger obstruction without
constructing a transition matrix on individual matchings.

For the rest of this section assume $0\le m\le d$. Write
\[
 \nu(r)=f(d-r)-b,\qquad
 C_K(s)=C_{p,K}(s_+,0),\qquad 0\le r\le d .
\]
For a term mapping a generator of $H_r$ to a generator of $H_z$
with coefficient of valuation $w$, charge the adjusted cost
\[
                  w-nb+\frac{\nu(r)-\nu(z)}2
\]
for a block of $n$ steps. Costs add along a path. The correction
depends only on endpoints and is bounded for fixed parameters.
Here $\nu(r)$ is the factorial excess at boundary size $r$.

\begin{lemma}[Two-step estimate]\label{double}
Take a diagram acting on a specified generator of $H_r$ in the
proof of Lemma~\ref{trans}. After collapsing the metric paths,
suppose its two remaining alternators have sizes $a$ and $D$,
before expanding any bijections. Compose with one more diagram.
The result has an expansion in generators of $H_u$, $0\le u\le m$,
in which each term has adjusted cost at least
\begin{equation}\label{twocost}
 \min_{0\le A\le a,\ 0\le B\le D}
 \left\{\nu(A)-\tfrac12 \nu(r)+\nu(B)+\tfrac12 \nu(u)
                    + C_{12}(A+B+u-m)\right\}.
\end{equation}
\end{lemma}
\begin{proof}
Collapse the remaining metric paths of the composite before
expanding either of the first two alternators. Perform all direct
internal traces. Denote the three sizes now by $A,D',E$ with
$A\le a$ and $D'\le D$. Same-half contractions give zero. Powers
of the loop scalar $d$ can be ignored for a lower bound. Up to
sign the internal trace factors are
\[
          \frac{(d-A)!}{(d-r)!}\,(d-D')!\,(d-E)! .
\]
Write $s$ for the number of edges from the first alternator to
the other two, and $t$ for the number between those two. Since
at most $2m$ legs reach outputs, $s+t\ge A+D'+E-m$.

Expand the first alternator only. Its $s$ contacts have eight
classes according to its own half and the target half. Suppose
a bijection matches $i$ pairs of contacts going to the second
alternator, $j$ pairs going to the third, and $l$ pairs going one
to each. These are the only matched pairs with both ends among
the contacts. They produce $i$ and $j$ further traces and $l$
new edges between the last two tensors. As in
Lemma~\ref{trans}, group the bijections by permuting within
each of the eight classes. The two signs cancel, so all
contributions in one orbit agree as tensors. If the class sizes
are $e_v$ and $n_{vw}$ is the number of matched pairs between
classes $v,w$, the orbit size is
\[
                   \frac{\prod_v e_v!}{\prod_{v<w} n_{vw}!}.
\]
Indeed a contact matched to an output is fixed by a stabiliser,
and simultaneous permutations of parallel matched pairs exhaust
the remaining stabiliser. For each matched pair subtract one
from the size of the class on the first half. The multinomial
formula shows that the orbit size is divisible by the product
of the factorials of the eight resulting sizes. Their sum is
$s-i-j-l$.

The second alternator now has size $B=D'-i$ and the third size
$E-j$. They have $t+l$ mutual edges. Expand the second,
producing $h$ additional traces on the third. As in
Lemma~\ref{trans}, its orbit factor is divisible by four
factorials with arguments summing to $t+l-h$. The new boundary
size is $u=E-j-h$. Combining the twelve factorials gives total
argument
\[
        s+t-i-j-h\ \ge\ A+B+u-m.
\]
By Lemma~\ref{allocation} they contribute at least the last
term of \eqref{twocost}. The trace factors have become
$(d-A)!(d-B)!(d-u)!/(d-r)!$. Substitution into the adjusted cost
proves the claim.
\end{proof}

\begin{prop}[Adaptive certificate]\label{adaptiveprop}
Suppose that for all $a,z\in\{0,\dots,m\}$ one has
\begin{equation}\label{nonneg}
                   \nu(a)+\nu(z)+2C_4(a+z-m)\ge0,
\end{equation}
with equality only if $C_4(a+z-m)=0$. Suppose there is a set
$\mathcal H\subseteq\{0,\ldots,m\}$, determined by the value of
$\nu$, such that every equality pair has exactly one endpoint in
$\mathcal H$. For each equality pair with $a\in\mathcal H$ and
each $0\le u\le m$, assume that
\begin{equation}\label{strict}
 \nu(A)-\tfrac12 \nu(a)+\nu(B)+\tfrac12 \nu(u)+C_{12}(A+B+u-m)>0
\end{equation}
for every $0\le A\le a$ and $0\le B\le\min(d,m+4q-a)$.
Then $M_p(d,b)>m$.
\end{prop}
\begin{proof}
By Lemma~\ref{trans}, a one-step adjusted cost is at least
\[
 \tfrac12(\nu(a)-\nu(r))+
 \tfrac12\{\nu(a)+\nu(z)+2C_4(a+z-m)\}\ \ge\ 0.
\]
Equality requires $\nu(r)=\nu(a)$ and an equality pair in
\eqref{nonneg}. The orbit valuation in Lemma~\ref{trans} must
then be zero. This forces every one of the four original edge
multiplicities to be at most $q$. In fact for two opposite
multiplicities $e,e'$ and $i\le\min(e,e')$ their contribution
$f(e)+f(e')-f(i)$ is at least $\max(f(e),f(e'))$. It follows
that $a+D-m\le4q$ before expanding the first alternator.

On each generator and for each individual diagram choose a block
as follows. If starting in $\mathcal H$ and a zero-cost term is
possible in its one-step expansion, keep the whole diagram
unexpanded and take one more step whenever available. The bound
on $D$ just proved permits Lemma~\ref{double} and
\eqref{strict} for the whole composite, regardless of the next
diagram. Every such two-step block has strictly positive cost.
Otherwise take one step. A zero-cost single step starting outside
$\mathcal H$ must enter $\mathcal H$. Apart from a possible final
single step, no two consecutive blocks can both have zero cost.
All positive costs are at least $1/2$.

Iterating an arbitrary integral linear combination of diagrams is
legitimate in this argument. At each boundary distribute the
next application into individual diagrams and choose the block
length before distributing its output into generators. This is
an exact expansion of the same iterate. On every path of length
$n$ the total adjusted cost tends uniformly to infinity, having
at least $\lceil n/2\rceil$ blocks and at most one terminal
exception. Removing the bounded endpoint correction gives
valuation strictly greater than $nb$ for all sufficiently large
$n$. Starting with a combination of generators of $H_0$ now
contradicts primitive return. Padding gives the conclusion.
\end{proof}

\begin{introtheorem}[Crossing a rank jump]\label{cross}
Let $p$ be an odd prime and let
$t=h p^2+jp$ with $h\ge1$, $p\nmid h$ and $0\le j<p$.
Set $b=f(t)$, $d=t+5q+k$, $1\le k\le4q$.
If either
\[
                   k\le(j+1)p
       \qquad\text{or}\qquad k\ge 4q-jp ,
\]
then
\[
                         M_p(d,b)=4q+2k .
\]
In particular
\[
 \boxed{M_5(25h+25+k,f(25h+5))=16+2k
                \quad(5\nmid h,\ h\ge1,\ 1\le k\le16).}
\]
At $h=2$ and $k=16$ this gives $M_5(91,13)=48$.
\end{introtheorem}
\begin{proof}
The upper bound is Theorem~\ref{B}, and the first range follows
from Theorem~\ref{high}. For the second range assume
$k>(j+1)p$ and put
\[
                 r=4q+k,\qquad m=4q+2k-1.
\]
Here $m\le d$ since $d-m=t+p-k>0$. For $0\le a\le m$ set
$x_a=\lceil(r-a)/p\rceil$ and call the index high when
$a\ge r+(j+1)p$. Write $\eta_a$ for its high indicator. Then
\[
                \nu(a)\ \ge\ x_a-\eta_a,
        \qquad \nu(a)=x_a-1\quad\text{when $a$ is high}.
\]
Indeed $d-a=t+q+r-a$ gives the first floor difference $x_a$ in
Legendre's formula. The only possible downward crossing of a
multiple of $p^2$ is at $hp^2$, since $d-m=t+p-k>(h-1)p^2$.
It occurs exactly at the high indices and costs just one
additional unit because $p\nmid h$. The high set is determined
by $\nu$, being precisely $\nu(a)\le-j-2$.

Since $m+4q=2r-1$,
$C_4(a+z-m)\ge(1-x_a-x_z)_+$. Thus the left side of
\eqref{nonneg} is at least
\[
                 1+|1-x_a-x_z|-\eta_a-\eta_z.
\]
This is positive with no high index and also with two, as both
$x$'s would be at most $-1$. Equality forces a unique high index,
say $a$, together with $x_a+x_z=1$ and $C_4(a+z-m)=0$.

Write $l=-x_a$ and $H=\lfloor(k-1)/p\rfloor$. Then
$1\le j+1\le l\le H\le3$ and $\nu(a)=-l-1$.
For $A,B,u$ as in Proposition~\ref{adaptiveprop} we have
\[
 \nu(A)\ge-l-1,\qquad \nu(B)\ge l+1,\qquad \nu(u)\ge-H-1 ,
\]
because $B\le2r-1-a\le r-lp-1$. Put
$\alpha=\nu(A)+l+1$, $\beta=\nu(B)-l-1$ and
$\gamma=-\nu(u)-l-1$. Then $\alpha,\beta\ge0$ and the
first four terms of \eqref{strict} sum to
$\alpha+\beta-\gamma/2$. We need only consider
$\gamma\ge2(\alpha+\beta)$. The floor bounds above give
\[
 A\ge r+(l-\alpha)p,\quad B\ge r-(l+1+\beta)p,
 \quad u\ge r+(l+\gamma)p ,
\]
using that $B$ is low. Consequently
\[
 A+B+u-(m+12q)\ge k-4q+1+(l-1+\gamma-\alpha-\beta)p
                 \ge1+(\gamma-\alpha-\beta)p
\]
since $k\ge4q-jp$ and $l\ge j+1$.
The first factorial floor alone contributes at least
$1+\gamma-\alpha-\beta$, proving \eqref{strict}.
The adaptive certificate
proves the required strict lower bound at $m$.
\end{proof}

For $p=5$, $d=91$, $b=13$ and $m=47$, the one-step test has
a genuine equality at $(17,42)$. A high step admitting equality
leaves an unexpanded middle alternator of size at most $21$.
The minimum doubled adjusted cost in \eqref{strict} is three.
Thus the second step, chosen before the first expansion, rules
out a return which the pairwise test alone allows.

\subsection{Integral representatives of a divided trace}
There is a different way to go beyond a one-step test. It
eliminates any simplicity requirement on a residue eigenvalue.
Work at an odd prime. Choose signed cycle multiplicities $m_s$,
$s\in\Z$, of total $d$, with $m_0=t$. Use $o$ bystanders, where
$2m=o+\sum_s |s|m_s$. Let $M$ denote the sum of distinct Laurent
monomials with this exponent multiset. Put
$P=\prod_{s\ne0}m_s!$.

\begin{prop}[Orbit representatives]\label{representative}
Suppose that all nonzero exponents of multiplicity at least $p$ have the same sign. If $\mathcal I_d(M e_o)$ is a $p$-adic unit, then
$M_p(d,f(t)+v_p(P))\le m$.
\end{prop}
\begin{proof}
Use the operator $T$ from Section~\ref{proofA} for this exponent
list. The proof of Lemma~\ref{trace} applies verbatim to the
sum of distinct Laurent monomials. On the rational subspace of
matching states alternating in the bystanders the trace is
$t!P\,\mathcal I_d(M e_o)$.

For each $s\ne0$ group its $m_s$ cycles by stage, with the
marked positions at stage zero and subsequent stages ordered
in the direction of the cycle. Let $W$ impose separate
alternation in each stage of each such group as well as in
the bystanders. This subspace is stable. Indeed the marked
outputs are alternating separately for each sign by the
determinant, and all other stages are carried by identities.
After at most $\max_s |s|$ steps every stage has this property.
Thus the quotient by $W$ within the bystander-alternating
space is nilpotent and its trace vanishes.

Tracing the zero slots gives $t! A_{d-t}$. Expand this smaller
alternator into its signed bijections and bend the negative
legs. Permute the marked input positions within each group of
size at least $p$. Use only these groups in the action and write $P_0$ for the product of their factorials. The action
is then free since it permutes endpoints on just one half.
Within an orbit the signed diagrams agree on $W$ by input
alternation. Keeping a single signed representative per orbit
gives a fixed integral diagram $U$ with
$T|_W=t!P_0 U|_W$. Hence $U$ preserves $W$ and has unit
trace there since $P/P_0$ is a unit.

By Lemma~\ref{lift} the reduction of $U$ is nonnilpotent.
Take the limits $E,H$ of powers of this fixed integral diagram
as in that lemma, restricting to the saturated lattice
$W\cap D_m$. Here $E$ has nonzero reduction already on that
lattice by its unit-trace test for $U$. Choose a primitive
$c=Ev$ there. Then $H T c=t!P_0 c$ and multiplying by a unit
gives the stated return. Only $T$ uses the supplied variable
tensor.
\end{proof}

\begin{introtheorem}[The entire first skipped window at three]\label{eight}
For every $u\ge1$ and $1\le k\le8$,
\[
 \boxed{M_3(9u+10+k,f(9u-1)+1)=11+2k.}
\]
In particular $M_3(35,7)=25$.
\end{introtheorem}
\begin{proof}
The lower bound works at every odd prime. Put
$t=p^2u-1$, $r=4q+p+k$, $d=t+r$, $b=f(t)+1$ and
$m=r+k-1$ with $1\le k\le4q$. In the cyclic test put $x=r-a$
and $y=r-c$ without truncating negative values.
Since $x\ge1-k>-p^2$,
\[
 f(d-a)-f(t)\ge\lceil x/p\rceil+\mathbf1_{x>0}
\]
by the first floor and the jump at $t+1$. Also
$B(a+c-m)\ge\max(0,\lceil(p+1-x-y)/p\rceil)$.
If $x+y>p$, the two factorials alone cost at least $2f(t)+3$.
If $1\le x+y\le p$ they cost at least $2f(t)+2$ and $B\ge1$.
Otherwise $B\ge2$ and
$\lceil(x+y)/p\rceil+B\ge2$. Thus $J(m)>2b$.

For the upper bound set $p=3$ and take $m_0=t$ and
\[
 m_1=5,\qquad m_{-1}=m_2=m_{-2}=2.
\]
Distribute $k$ further occurrences in the order $3,-3,4,-4$,
filling each exponent to multiplicity two before the next.
Let $o$ be the number of odd occurrences. Then
$\sum_s |s|m_s+o=2(11+2k)$ and $v_3(P)=1$.
We show $P\mathcal I_d(M e_o)$ is divisible by three exactly
once, so Proposition~\ref{representative} applies.

Here are the finite trace computation and its justification.
Write $z_s$ for variables indexed by the eight nonzero exponents
from $-4$ to $4$ and $w$ for a bystander variable. Factorials
below use multi-index notation. Define
\[
 c_j=[x^j]\log(1+\textstyle\sum_s z_s x^s),\qquad
 h_j=c_j+c_{-j}\quad (j>0).
\]
We need the coefficient of $z^{\mathbf m}w^o/\mathbf m!$ in
\begin{align*}
 G&=\exp H,\\
 H&=d c_0+\sum_{j>0,\ j\ {\rm even}} h_j
     +\sum_{j>0}\left(\frac{j}{2}h_j^2+(-1)^{j-1}h_jw^j\right).
\end{align*}
Indeed expand $\prod_i(1+\sum_s z_s x_i^s)(1+w x_i)$ before
orthogonal integration. Its ordinary target coefficient is $M e_o$.
After taking logarithms the nonconstant power sums
$\sum_i x_i^j$ and $\sum_i x_i^{-j}$ coincide on the orthogonal
group. In total absolute weight at most $2d$, their joint moments
are those of independent Gaussian variables of means
$\mathbf1_{2\mid j}$ and variances $j$ for $j>0$. To see this,
the integral of a product of power sums is the trace of a
permutation of the prescribed cycle lengths on the invariant
tensors by averaging. Odd weight gives zero. For even weight at
most $2d$ all matchings are independent and span by the proof of
Lemma~\ref{trace}. A fixed matching either pairs two cycles of
equal length with $j$ possible shifts or pairs a single even
cycle antipodally. These are precisely the terms of the Gaussian
moment expansion. The required weight bound holds since
$11+2k\le d$ and combining exponents cannot increase absolute
weight. The logarithm for the bystanders adds
$(-1)^{j-1}w^j/j$ to $h_j$. Applying the Gaussian exponential
formula cancels the pure bystander terms and gives $H$ above.

Use divided powers in the $z$ variables only. The coefficient
of $z^\alpha/\alpha!$ in $c_j$ for $\alpha\ne0$ equals
$(-1)^{|\alpha|-1}(|\alpha|-1)!$ when $\sum_s s\alpha_s=j$
and is zero otherwise. Products therefore use integral binomial
multiplicities. From $\partial_iG=G\partial_iH$ with any
$\alpha_i>0$ one obtains the polynomial recurrence
\[
 G_\alpha=\sum_{0<\beta\le\alpha,\ \beta_i>0}
   \binom{\alpha-e_i}{\beta-e_i}H_\beta G_{\alpha-\beta},
 \qquad G_0=1 ,
\]
where $e_i$ is the coordinate unit vector. All calculations
can thus be made modulo nine, using $1/2=5$ there. The only
rank dependence is $d\equiv19+k\bmod9$. Direct evaluation by
\texttt{moments.cpp} gives
\[
\begin{array}{c|rrrrrrrr}
 k&1&2&3&4&5&6&7&8\\\hline
 [w^o]G_{\mathbf m}\bmod9&6&3&3&6&6&3&3&6
\end{array}
\]
as required.
\end{proof}

\section{Examples, limitations and reproducibility}
The left table compares $M_3(d,0)$ with the upper bounds of
$U(d)$ and $W(d)$. The right table gives the basic,
one-step and refined lower bounds alongside the upper bound at
positive loss. The cyclic lower bound is denoted by $J_*=\min\{m\ge0:J(m)\le2b\}$.
\begin{center}
\small
\begin{tabular}[t]{rrrr}
\toprule
$d$&$M_3(d,0)$&$U(d)$&$W(d)$\\\midrule
11&10&15&25\\
16&20&32&56\\
24&42&72&132\\
100&650&1250&2450\\
\bottomrule
\end{tabular}
\qquad
\begin{tabular}[t]{rrrrrrrr}
\toprule
$p$&$d$&$b$&$L(d-pb)$&$\beta_1$&$\max_n\beta_n$&$J_*$&$L(d-t_b)$\\\midrule
3&20&3&10&12&12&13&16\\
3&35&7&16&18&19&25&30\\
5&91&13&28&32&38&43&48\\
\bottomrule
\end{tabular}
\end{center}
At $p=3,d=11$ the minima for $b=0,1,2,3,4$ are respectively
$10,6,3,3,0$. A closed formula at all higher losses remains open.
The second and third intervals in the table collapse to
$25$ and $48$ by Theorems~\ref{eight} and~\ref{cross}, respectively. In the first row $M_3(20,3)=13$ by Theorem~\ref{divided}. At $m=12$ the minimum $J=7$ is attained
by $(a,c)=(6,12)$, whereas $m=13$ allows $J=6$ at $(9,12)$.
Feasibility in the relaxation does not decide existence of a return.
The higher factorial theorem gives $M_3(20,4)=10$ and $M_3(30,5)=24$. The lifting proof is constructive at any
fixed precision by eventual periodicity, without a claim of
practical running time for constructing the full state.

\newpage
\section*{Code and reproducibility}
For Theorem~\ref{eight} run
\texttt{moments.cpp} (GNU C++17). The independent
\texttt{adaptive.py} checks the lower-bound arithmetic and
the critical transitions of the rank-91 example.
The accompanying \texttt{check.py} enumerates the signed contraction
orbits for $a\le5$, compares the two-variable minimum with all
transition cycles in small ranks by shortest paths, and checks the
two higher-loss families on finite samples. It also runs
\texttt{checks\_first\_part.py}, which checks the centring and
optimisation formulas, the triangular tableau minor and the
congruence in small ranks. It compares Lemma~\ref{allocation} with
direct minimisation and computes the finite maxima in the table.
It also computes traces independently by
alternant coefficient extraction. Given the Laurent exponent list,
multiply its monomial symmetric polynomial by the exterior character
and the Vandermonde determinant. For each strictly decreasing
exponent list the coefficient is the corresponding Schur coefficient
after subtraction of the staircase $(d-1,\ldots,0)$. Sum the
coefficients with all resulting parts even using \eqref{average},
or with successive parts paired equally for the symplectic test.
A common even shift may be omitted, since it preserves the test.
The script exploits the sign of permutations in the determinant by
using deletion of rows and columns. At $p=3$, $d=11$ this gives
integer trace $320$, as compared with the predicted residue two.
These illustrative checks do not enter
the proofs. The separate finite computation in
Lemma~\ref{certificate} is part of the proof of
Theorem~\ref{divided}. Use GNU C++17 to compile
\texttt{transfer.cpp} with \texttt{-DSTEP=1} and \texttt{-DSTEP=2}.
Each sparse row records zero-based column indices followed by
nonzero residues. The script \texttt{spectrum.py} accepts both
output paths. It uses Python and FLINT and verifies each
polynomial by two methods. No quantifier elimination was run
for the numerical examples.

The paper and its reproducibility supplement are archived together
at Zenodo \cite{archive}, DOI \href{https://doi.org/10.5281/zenodo.25908707}{10.5281/zenodo.25908707}. The supplement
includes the programs, reference outputs and instructions for
running the checks in a clean working directory.

\section*{Provenance statement}
OpenAI ChatGPT and Codex assisted with the mathematical arguments, writing and computational checks. The arguments are presented for independent review. No formal verification is claimed.

\end{document}